\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\title{Arithmetic Recovery from Endomorphisms and the Rank-Two Fontaine--Mazur Conjecture}
\author{Christopher D. Long}
\date{30 December 2026}
\hypersetup{pdftitle={Arithmetic Recovery from Endomorphisms and the Rank-Two Fontaine--Mazur Conjecture},pdfauthor={Christopher D. Long}}
\newcommand{\Q}{\mathbb Q}\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}

\newcommand{\SO}{\mathrm{SO}}\newcommand{\GS}{\mathrm{GSpin}}
\newcommand{\Spn}{\mathrm{Spin}}
\newcommand{\End}{\operatorname{End}}\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\one}{\mathbf1}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\Ad}{\operatorname{Ad}}\newcommand{\Lie}{\operatorname{Lie}}

\newcommand{\Sym}{\operatorname{Sym}}\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\OO}{\mathcal O}

\newcommand{\GL}{\mathrm{GL}}

\newcommand{\lab}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\begin{document}
\newcommand{\A}{\operatorname{Ad}^{0}}
\newcommand{\PG}{\operatorname{PGL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\wt}{\operatorname{HT}}
\newcommand{\mc}{\mathcal C}
\newcommand{\widthHT}{\operatorname{wd}}
\newcommand{\Gal}{\operatorname{Gal}}
\maketitle
\begin{abstract}
We study when a two-dimensional geometric Galois representation can be recovered from cohomology realizing its adjoint. We give an unconditional odd-multiplicity criterion and a conditional criterion in terms of labelled Hodge--Tate widths. For a fixed smooth projective family over a curve and points of bounded degree, we prove that the possible failures of recovery in the tensor categories of the fibers lie in finitely many potential projective classes. A varying adjoint comes from the first cohomology of an abelian scheme after finite base change. Separately, assuming explicit reciprocity and low-weight statements, we obtain cohomological realization in rank two over the rationals and for regular representations with potentially totally real projective descent, including mixed parity. We also treat essentially self-dual rank three over the rationals under these assumptions.
\end{abstract}

\section{What is to be recovered?}
Fix a number field $F\subset\overline{\Q}$, write $G_F=\Gal(\overline{\Q}/F)$ and use $\overline{\Q}_\ell$ coefficients with finite fields of definition. Call a continuous representation \emph{geometric} if it is unramified almost everywhere and de Rham at every place above $\ell$. Call it \emph{realized} if it belongs to $\mc_F$, the category of subquotients of finite sums of
\[
 H^j_{\mathrm{\acute et}}(X_{\overline{\Q}},\overline{\Q}_\ell)(t)
\]
for smooth projective $X/F$. For an irreducible object one term suffices, by filtering the sum. We use only the subquotient formulation of Fontaine--Mazur \cite{FM}. In particular no algebraic projector onto a prescribed subspace is required. Write $\langle W_i\rangle$ for the category generated under finite sums, duals, tensor products and subquotients, including the unit.

K\"unneth and Poincar\'e duality make $\mc_F$ closed under these operations. Restriction and finite induction preserve realization. Indeed, viewing a smooth projective $K$-scheme over $F$ for finite $K/F$ induces its cohomology by the decomposition over $\overline{\Q}$. The unit and trace split a representation off the induction of its restriction in characteristic zero. Thus potential realization suffices. The geometric condition is stable under subquotients, tensors and duals and descends under finite extension by de Rham descent \cite{BC}. A geometric character is realized by the rank-one theorem, via algebraic Hecke characters and CM \cite{Pat,Serre,CM}.

\lab{Question} For absolutely irreducible geometric $V$, does
\[
       \End V\in\mc_F\quad\Longrightarrow\quad V\in\mc_F
\]
hold? For rank two $\End V=\one\oplus\A V$, with $\A V$ the trace-zero part. A geometric linear lift of the projectivization which is realized after finite extension would suffice. After identification of projective spaces the ratio is a scalar character, a line in a geometric Hom space, hence itself realized. The missing step is the construction of that lift. The analogous complex local-system problem \cite{LS,Long} does not furnish one on $\operatorname{Spec} F$.

\subsection{Organization and scope}
Theorem~\ref{t:ex} detects the standard representation inside tensor constructions. Theorem~\ref{t:width} trades a bound on the widths of the generators for the low-weight hypotheses stated in Section~\ref{sec:norm}. Theorem~\ref{t:tr} takes a different route. Only the three-dimensional adjoint needs an automorphic match. Its inverse transfer supplies a projective comparison, even when the linear representation does not descend. Corollary~\ref{c:Q} also gives the shorter direct argument over $\Q$. Theorems~\ref{adj} and~\ref{t:finite} concern families and use none of these arithmetic hypotheses. Theorem~\ref{par} records an independent test requiring realized spin modules for a specified list. Throughout, potential projective equivalence means conjugacy of the projective representations on a common finite extension.

\begin{lem}\label{l:scalar}
If $V$ is geometric, $\End V$ is realized and $V^{\otimes a}$ has a nonzero realized subquotient for some $a>0$ prime to $n=\dim V$, then $V$ is realized. Both assumptions may be tested after a common finite extension.
\end{lem}
\begin{proof}
Set $T=V^{\otimes a}$. Its endomorphisms are realized. If $S$ is the given subquotient, then $T\otimes S^\vee$ is a subquotient of $\End T$, so evaluation after tensoring with $S$ gives $T$. Also $V^{\otimes n}$ is realized by the very same argument using $\det V$. Write $1=ua+vn$. Use dual tensor powers for negative coefficients and contract opposite pairs to obtain $V$ as a quotient.
\end{proof}

The coprimality condition reflects an actual obstruction to a formal proof. In $\Rep(\SL_2)$ take the subcategory pulled back from $\PG_2$. It contains the endomorphisms and determinant of the standard module, and every even tensor power. The central element $-1$ excludes the standard module. This example tests the tensor argument only.

\section{Extracting a cohomological factor}
For an embedding $\tau:F\hookrightarrow\overline{\Q}_\ell$ put
$\widthHT_\tau W=\max\wt_\tau W-\min\wt_\tau W$, taking $\Q_\ell(-1)$ of weight $1$. Widths add under tensor product. Under restriction the labels pull back. Write $g_\tau=\widthHT_\tau V$.

For irreducible $V$ of rank two, if the projective image is not Zariski dense in $\PG_2$, $V$ is realized. Indeed the identity component of a proper algebraic subgroup is solvable. On a suitable finite normal extension the restriction is semisimple by Clifford theory (the sum of translates of a simple submodule is the whole space) and triangularizable, hence a sum of characters. In the dense case density persists on all open subgroups and $\A V$ stays irreducible.

\begin{thm}[Extraction]\label{t:ex}
Let $V$ be geometric of rank two with dense projective image. Suppose
$\A V\in\langle W_1,\ldots,W_s\rangle$ for semisimple realized $W_i$.
After finite extension $K/F$ some simple summand $W$ of a restricted $W_i$ has the form
\[
  W\simeq\Sym^k V\otimes M,\qquad k\ge1,
  \qquad \widthHT_\tau W=k g_\tau+\widthHT_\tau M
\]
with $M$ irreducible geometric over $K$. Here and below $V$ on the right denotes its restriction. Moreover $\End M$ is realized. If $k$ and $\dim M$ are odd then $V$ is realized unconditionally.
\end{thm}
\begin{proof}
Pass to connected joint algebraic monodromy $G$ of $V\oplus\bigoplus W_i$. This requires only a finite extension. The joint group is reductive by semisimplicity and faithfulness. Over the coefficient closure exactly one simple ideal $\mathfrak s$ in its derived Lie algebra maps nontrivially to $\mathfrak{pgl}_2$. Indeed the map is onto, the center maps to zero and the images of distinct simple ideals commute. This ideal is $\mathfrak{sl}_2$. If it acted trivially on every generator it would act trivially on the adjoint, which is impossible.

Choose a simple summand $W$ on which it acts nontrivially. Its $\mathfrak s$-isotypic components are $G$-stable since the group is connected and the ideal is normal with only inner automorphisms. There is just one type, of highest weight $k\ge1$. The restriction of $V$ to the ideal is standard. Take
\[
 M=\Hom_{\mathfrak s}(\Sym^k V,W)
\]
with the actual conjugation action of $G$. Evaluation is a $G$-equivariant isomorphism. This constructs an honest multiplicity space without splitting a central quotient of $G$. It is irreducible by simplicity of $W$ and geometric as a subrepresentation of the Hom. The weights of the symmetric power are the arithmetic progression from $ka_\tau$ to $kb_\tau$ with step $b_\tau-a_\tau$ for weights $a_\tau\le b_\tau$ of $V$, counted with multiplicity. This proves the formula. Scalar endomorphisms in the first tensor factor embed $\End M$ into $\End W$.

For $m=\dim M$, $W^{\otimes m}$ contains $(\Sym^k V)^{\otimes m}\otimes\det M$ by alternating the multiplicity factors after reordering. Untwist by the realized character $\det M$. The result embeds into $V^{\otimes km}$. Apply Lemma~\ref{l:scalar}.
\end{proof}

\begin{cor}\label{c:odd}
Under the hypotheses of Theorem~\ref{t:ex}, suppose at some label of positive gap every generator has width strictly less than $2g_\tau$, and every simple summand after passage to connected joint monodromy has dimension odd or $2\bmod 4$. Then $V$ is realized.
\end{cor}
\begin{proof}
At any extension of this label the theorem forces $k=1$. Thus the chosen summand is even-dimensional with odd half-dimension.
\end{proof}
One may replace the strict width test by the absence in every generator of three weights in progression with step $g_\tau>0$. If $k\ge2$, any weight of $M$ translates such a progression into $W$. Dimensions must be tested on simple summands, since extra direct summands can change the residue of the total rank.

\section{Simultaneous normalization}\label{sec:norm}
We separate three external hypotheses over number fields. All apply only to irreducible geometric representations.
\begin{itemize}
\item \textbf{(U)} If all labelled weights are zero, the image is finite.
\item \textbf{(A)} If all labelled weights lie in $\{0,1\}$, the representation is realized.
\item \textbf{(P)} For one fixed complex identification of coefficients all Frobenius roots have absolute value $(Nv)^{w/2}$ for one integer $w$ on an infinite set of unramified places $v$, in geometric Frobenius convention.
\end{itemize}
We give source details below. The normalization lemma is unconditional.

\begin{lem}\label{l:norm}
Let $B$ be geometric of rank $n$, with $\widthHT_\tau B\le1$ for all labels. Put $d_\tau=\sum\wt_\tau B$ with multiplicities. Identify the labels with complex embeddings. For every complex conjugation $c$ on $\overline{\Q}$ we have
\[
                     d_\tau+d_{c\tau}=D
\]
with a single integer $D$. If $n\mid D$ or $n=2$, after a finite extension there is a geometric character $\lambda$ such that $B\otimes\lambda$ has all weights in $\{0,1\}$. If every width is zero we can instead make all weights zero.
\end{lem}
\begin{proof}
The identity is the purity of the algebraic Hecke character $\det B$, including its conjugates. We recall why the character construction works. On a normal number field $L$ containing $F$ and $i$, a list of integers $h_\tau$ with $h_\tau+h_{c\tau}$ constant for all conjugations is invariant under the normal subgroup generated by products of two conjugations. Its fixed field is CM, since all conjugations induce the same central involution, nontrivial on $i$, with totally real fixed field. The list descends to that CM field. A CM infinity type with integral entries and constant pair sum occurs for an algebraic Hecke character \cite[\S2.3]{Pat}. Equivalently, on units its algebraic monomial has absolute value one at all embeddings, hence takes root-of-unity values. A sufficiently deep congruence kills these values, and extension from principal ray ideals gives the character. Pull back along the norm and choose the avatar or inverse according to convention. Conversely the unit theorem applied to every conjugate of an algebraic character gives the pair-sum identity, the sum being independent of $c$ by averaging. We work on $L$ from now on.

If all widths vanish take $h_\tau=-d_\tau/n$. Otherwise let $r_\tau$ be the residue of $d_\tau$ in $[0,n-1]$. For $r_\tau>0$ the upper of two consecutive weights occurs $r_\tau$ times. A normalized sum $e_\tau$ must equal $r_\tau$ there. At residue zero all weights coincide and either $0$ or $n$ is allowed.

If $n\mid D$, conjugations pair nonzero residues to sum $n$ and preserve the zero locus. Set $e_\tau=r_\tau$ off that locus. On it take $0$ or $n$ according as $\tau(i)=i$ or $-i$. Each pair sums to $n$. In the remaining case $n=2$ and $D$ odd, each pair has residues $0,1$ in some order. Simply put $e_\tau=r_\tau$ everywhere. Now
\[
                         h_\tau=(e_\tau-d_\tau)/n
\]
is integral with constant pair sum, so the preceding construction applies. The multiplicity computation proves the asserted weight bound.
\end{proof}

\lab{Exact obstruction in higher rank} If $s=D\bmod n$ is nonzero, examine all conjugate pairs with both residues nonzero. A twist into $\{0,1\}$ exists after finite extension exactly when the sums on these pairs do not take \emph{both} values $s$ and $s+n$. Indeed the two entries are forced there, and any embedding and conjugation lift to a normal enlargement. On the other pairs one residue is zero and the other $s$. Choose the zero-side entry uniformly as $0$ or $n$ to match the forced sum, choosing $0$ if there is no constraint. For example with $n=4,D=2$ the pairs of determinant sums $(1,1)$ and $(3,-1)$ have forced residue sums $2$ and $6$. This is an obstruction for formal weight data, with no claim that an irreducible geometric representation has these labels.

For irreducible $B$, (P) gives $D=nw$ by taking the determinant at a common good place from this infinite set, since a weight $w$ eigenvalue has absolute value $(Nv)^{w/2}$. Consequently (A) gives realization in rank two at width at most one over every number field, and (A) with (P) gives the same in all ranks. Indeed apply (A) to each constituent after restriction and twisting, use semisimplicity on finite normal restriction, then untwist and induce. At width zero (U) alone suffices by the same argument. Finite-image representations occur in degree zero.

\begin{thm}[Width criterion]\label{t:width}
Let $V$ be irreducible geometric of rank two. Allow a finite extension in choosing semisimple realized generators for $\A V$. The following conditions are equivalent under (U).
\begin{enumerate}
\item $V$ is realized.
\item There are such generators with $\widthHT_\tau W_i\le g_\tau$ for every $i,\tau$.
\end{enumerate}
Under (A) and (P) alone one may equivalently allow $\widthHT_\tau W_i\le g_\tau+1$.
\end{thm}
\begin{proof}
Use $V$ as generator for necessity. For sufficiency reduce to dense image. In the first case some gap is positive or the width-zero result already applies. Theorem~\ref{t:ex} forces $k=1$ and $M$ of width zero everywhere. In the second case, if all gaps are at most one, apply Lemma~\ref{l:norm} directly. Otherwise at a label with gap at least two one has $g_\tau+1<2g_\tau$, again forcing $k=1$. Now $M$ has width at most one everywhere, so is realized. In both cases $W\otimes M^\vee$ contains $V$ by the scalar line.
\end{proof}

For instance, if $\A V$ is generated by first cohomologies of abelian varieties, Artin representations and Tate twists, then $g_\tau\le1$ for every label in the dense case by Theorem~\ref{t:ex}. Thus (A) suffices. Conversely the stronger version of (A) giving Artin, Tate and abelian realizations yields precisely this type of generation after finite extension for width at most one.

\lab{Limit of the argument} Taking $\A V$ itself as generator costs $2g_\tau$. The extraction then has $k=2$ and $M=(\det V)^{-1}$. Even perfect knowledge of this multiplicity space does not recover the standard module. This is the precise point at which the unrestricted implication exceeds the criterion.

\section{A separate route through totally real descent}
Here is a precise external input. For $r=2,3$, write \textbf{(R$_r$)} for the following reciprocity statement over totally real fields $E$. Every irreducible geometric rank-$r$ representation has a cuspidal $\GL_r(\mathbb A_E)$ match. At almost all finite places the Satake multiset equals the geometric Frobenius multiset under a fixed identification with $\C$. At every real place the parameter on $\C^\times$ is a sum of characters
\[
              z^{-p_j}\bar z^{-q_j},\qquad
       \{p_j\}=\wt_\tau,\qquad p_j+q_j=w
\]
for a single integer $w$. The identifications transport embeddings as well as coefficients. This includes archimedean compatibility, which is essential to the proof.

We use the local parameters in the normalization for which the unramified local polynomial is $\prod_j(1-\alpha_j T)$ on both sides, with no extra power of the norm. For the adjoint argument below even a common scalar on all three roots would have to be controlled before deducing self-duality. A common scalar on the two roots of the inverse transfer will cancel.

\begin{thm}[Potential projective descent]\label{t:tr}
Assume (R$_3$). Let $V$ be irreducible geometric of rank two over $F$, with $g_\tau>0$ everywhere and at least one $g_\tau>1$. Suppose that on some finite extension the projectivization of $V$ is the restriction, up to conjugacy, of a continuous $\PG_2$ representation over a totally real field $E$. Then $V$ is realized. No parity condition on the gaps is needed. For gaps all equal to one the same conclusion holds under (A) alone. In the dense case (R$_3$) alone still suffices there if $[E:\Q]$ is odd or the inverse transfer below has a discrete series component at a finite place.
\end{thm}
\begin{proof}
Assume projective density and choose a common extension $L$ of $F,E$ giving the identification. Let $P$ be the descended projective representation. The representation $D=\Ad P$ on $\mathfrak{sl}_2$ is irreducible, orthogonal with determinant one, and geometric. Indeed $D|_{G_L}=\A V|_{G_L}$, giving de Rham descent and finite ramification outside the bad primes and those ramified in $L/E$. The trace pairing is invariant, and the image is dense in $\SO_3$ because it already is on $G_L$. The coefficient field can be enlarged finitely, using coset representatives and a matrix for the conjugacy. At every label of $E$ its weights are $-g,0,g$ for the common gap at all extensions to $L$.

Apply (R$_3$) to $D$. The cuspidal match $\Pi$ has trivial central character and is self-dual by the unramified polynomials and strong multiplicity one. Indeed their roots are $1,x_v,x_v^{-1}$, with multiplicities, since conjugation by a $2\times2$ matrix has these eigenvalues on trace-zero matrices. Compare determinants first and then compare $\Pi$ with $\Pi^\vee$. By Ramakrishnan's Theorem A \cite{Ram}, $\Pi=\Ad\pi$ for a cuspidal $\GL_2$ representation $\pi$ over $E$ (the extra quadratic character is the central character of $\Pi$). Here $\Ad$ denotes the Gelbart--Jacquet transfer divided by the central character \cite{GJ}.

At a real place the multiset of $q$'s equals that of the $p$'s by conjugation in $W_{\mathbb R}$. Thus $w=0$ and the three characters are $1,(z/\bar z)^{\pm g}$. The two-dimensional parameter of $\pi$ cannot be a sum of characters of $W_{\mathbb R}$, whose restrictions would both be invariant under complex conjugation. For an induced parameter of angular exponent $m$ the two nontrivial adjoint characters are $(z/\bar z)^{\pm m}$, by taking the ratio of the inducing character and its conjugate. Hence the discrete series weight is $k=g+1$ at this place. This uses the local symmetric-square transfer at infinity. Explicitly, if the inducing character restricts on the unit circle to $e^{i m\theta}$, its ratio with the conjugate restricts to $e^{2i m\theta}$, so $|m|=g$. The remark following the weight definition in \cite[\S2.1]{BR} permits a single global twist into their normalization. It leaves the adjoint unchanged.

The exact condition $(*)$ of \cite[Thm.~2.5.1]{BR} is that in parallel weight two the field degree be odd or a finite component be discrete series. It is vacuous when some $g>1$. Suppose it holds. Blasius--Rogawski \cite[Thm.~2.6.1]{BR} gives a rank-two realization $B$ over $E'=E K_0$, $K_0$ imaginary quadratic over $\Q$, matching the base change of $\pi$ times a Hecke character. Indeed parts (i) and (ii) give rank two over the coefficient field and equality of the local factors at good places. Choose the coefficient embedding into $\overline{\Q}_\ell$ corresponding to the complex one through the identification in (R$_3$). The motive in their category of absolute Hodge motives has realized $\ell$-adic fiber by construction from projective cohomology, tensor operations and projectors. This argument uses the theorem over $E'$ itself and requires no descent of that motive to $E$. We use only the realization of the product. The correcting Hecke character need not individually be algebraic. Replace $B$ by its semisimplification, still realized as a sum of subquotients.

At a good place of $E^\prime$ above $v$ of residue degree $f$ the adjoint eigenvalues are $1,(\alpha_v/\beta_v)^{\pm f}$ for Satake parameters $\alpha_v,\beta_v$ of $\pi$. This follows from unramified base change and cancels both the twist and any common normalization. Thus $\A B\simeq D|_{G_{E'}}$ by Chebotarev and Brauer--Nesbitt. Semisimplicity of $\A B$ follows from reductivity of the monodromy of semisimple $B$.

Over $LE'$ the adjoints are irreducible. The restriction of $D$ remains irreducible by projective density on $G_L$. An intertwiner respects the trace forms up to a scalar by Schur's lemma. Rescale it to an isometry and change sign if necessary to obtain determinant one in compatible matrix bases. Since $\PG_2\simeq\SO(\mathfrak{sl}_2)$ by conjugation, the projectivizations agree up to conjugacy. Consequently $B\simeq V\otimes\lambda$ there, with $\lambda$ the scalar ratio. It is multiplicative and continuous by the matrix equality and geometric as a line in $V^\vee\otimes B$. Untwist by the realized character and use finite induction. For all gaps one without $(*)$, use (A) and Lemma~\ref{l:norm}.
\end{proof}

\begin{cor}\label{c:Q}
Under (R$_2$) over $\Q$ and (U) in rank two over $\Q$, every irreducible geometric rank-two representation of $G_{\Q}$ is realized. Over a totally real field the same conclusion holds under (R$_3$), (A) and (U) when the gaps are either all positive or all zero.
\end{cor}
\begin{proof}
Over $\Q$ subtract the smaller weight by a Tate twist. In the repeated case use (U). For weights $0,g$ with $g>0$, conjugation interchanges the two characters at infinity in (R$_2$), since $w=g$. The parameter is induced with angular exponent of absolute value $g$. This is precisely the discrete series of weight $g+1$ in the motivic normalization of \cite[\S2.1]{BR}. Deligne--Scholl \cite{Scholl} realizes its unramified eigenvalues in cohomology, so Chebotarev gives the claim. Equivalently apply \cite[Thm.~2.5.1]{BR} and descend, since $[\Q:\Q]$ is odd also in weight two. For a totally real field take $E=F$ in Theorem~\ref{t:tr}, or apply the width-zero argument. Over a totally real field a determinant character has constant labelled weight, so in the all-zero-gap case one Tate twist suffices.
\end{proof}

\lab{An intrinsic descent test} For dense image, take $L/\Q$ finite Galois containing $F$ and set $p=\mathbb P(V)|_{G_L}$. The stabilizer of the isomorphism class of $p$ under conjugation in $G_\Q$ contains $G_F$. Its fixed field is totally real precisely when the class is fixed by every complex conjugation. In this case $p$ extends to that stabilizer. Indeed, to $s$ in it assign the unique $u_s\in\PG_2$ satisfying
\[
                 p(shs^{-1})=u_s p(h)u_s^{-1}\quad(h\in G_L).
\]
Uniqueness follows from density and trivial center, and gives $u_{st}=u_su_t$. The extension is continuous on the open subgroup $G_L$ and therefore everywhere. Its matrices have a common finite field of definition by finite index. Conversely a potential totally real descent gives this invariance after enlarging $L$ to contain the descent and comparison fields. The test concerns conjugation of the \emph{representation}, a stronger condition than symmetry of its labelled weights.

\subsection{An application without a given linear lift}
\begin{thm}\label{t:three}
Under (R$_3$) over $\Q$ and (U) in rank three over $\Q$, every irreducible geometric essentially self-dual rank-three representation over $\Q$ is realized. No pre-existing rank-two lift is required. In arbitrary rank three over $\Q$, the remaining case in this argument has connected derived monodromy $\SL_3$ and weights $0,h,2h$ up to Tate twist, $h>0$.
\end{thm}
\begin{proof}
The two exponent multisets agree by conjugation in the real Weil group. Hence the weights are $a-h,a,a+h$ for integers $a,h$, $h\ge0$. If $h=0$, twist and use finite image. Suppose first that the representation $T$ is essentially self-dual. An equivariant nondegenerate pairing has multiplier $\mu$ and is symmetric by odd dimension. Write $\Delta=\det T$. Then $\Delta^2=\mu^3$, so $T_0=T\otimes(\mu/\Delta)$ is orthogonal of determinant one. The multiplier is a geometric character as a quotient of $T^{\otimes2}$. We may untwist at the end. The weights of $T_0$ are $-h,0,h$.

For $h>0$ apply the proof of Theorem~\ref{t:tr} directly to $T_0$. Its unramified roots are reciprocal with an additional $1$ by special orthogonality. Thus the inverse transfer exists and has weight $h+1$ up to twist. Condition $(*)$ holds even for $h=1$ since $[\Q:\Q]=1$. Over an imaginary quadratic field we obtain a realized $B$ with $\A B\simeq T_0$ there, by the same comparison of characteristic polynomials. This part of the argument needs only semisimplicity on restriction, without density. Finite induction and untwisting finish the self-dual case.

Finally pass to connected algebraic monodromy by a finite normal extension. Clifford theory and primality of three give either a sum of characters or an irreducible restriction. In the latter case the semisimple derived Lie algebra acts irreducibly since the connected center is scalar. It is simple, by the tensor description of irreducibles of products. The only possibilities in $\mathfrak{sl}_3$ are $\mathfrak{sl}_2$ in its symmetric square and $\mathfrak{sl}_3$ itself, by the classification of simple Lie algebras of dimension at most eight. In the former case the unique invariant symmetric form line for the derived group is preserved by the entire group, giving essential self-duality over $\Q$.
\end{proof}

\section{Varying adjoints and first cohomology}
\newcommand{\K}{\overline{\Q}_\ell}
\newcommand{\R}{\mathbb R}
Let $f:X\to U$ be smooth projective over a smooth geometrically connected curve over a number field $K$. Fix $\ell$, write $\Pi=\pi_1(U)$, and let $W$ be a finite direct sum of systems $R^jf_*\K(t)$. Denote the arithmetic algebraic monodromy by $J$ and the identity component of the geometric algebraic monodromy by $N$. The latter is normal and semisimple by comparison and Deligne's theorem \cite[Cor.~4.2.9]{Del}, applied in each degree. We use finite étale covers and finite constant field extensions freely, taking a geometrically connected component over its field of constants. They can make both closures connected by taking kernels of the finite component actions. In detail, first make the arithmetic closure connected, then on the geometric subgroup separate the finitely many other components by an open normal subgroup of $\Pi$ using the induced profinite topology. Open restriction does not shrink either identity component.

The following argument adapts the weight-one construction in \cite[\S\S9--10]{CS}. Instead of assuming rigidity, we obtain the Hodge input at every coefficient embedding from the rational geometric monodromy algebra. All assertions concern a fixed prime.
\begin{thm}\label{adj}
For any simple ideal $\mathfrak s\simeq\mathfrak{sl}_2$ of $\Lie N$, pass to a finite cover and number field so that $\Pi$ preserves the ideal. On a further such cover its conjugation representation on $\mathfrak s$ is isomorphic to $\A S_\ell$ for a rank-two arithmetic summand $S_\ell$ of $R^1$ of an abelian scheme.

In particular an oriented orthogonal rank-three relative summand of the semisimplification of $W$ is potentially constant in the geometric direction or has this description. In the second case every smooth fiber has labelled Hodge--Tate weights in $\{-1,0,1\}$.
\end{thm}
\begin{proof}
Here $\A$ means the trace-zero endomorphisms of a rank-two system. The finite permutation of simple ideals can be killed first. The connected semisimple geometric image on a three-space is either trivial or all of $\SO_3$, since a proper Lie subalgebra of $\mathfrak{sl}_2$ is solvable. In the latter case the differential identifies exactly one simple ideal with $\mathfrak{so}_3$ equivariantly for conjugation. The standard representation of $\SO_3$ is its adjoint. Indeed the kernel of the action on the semisimplification is unipotent and meets the semisimple normal group $N$ trivially.

\lab{Betti model} Choose one cohomological degree on which the ideal acts nontrivially. Its action there is faithful as a Lie algebra by simplicity. Thus we may work in the endomorphisms of one pure variation, even for a list of degrees. Fix embeddings for comparison. The geometric group is obtained by scalar extension from the Zariski closure of topological monodromy in rational Betti cohomology. Indeed polynomial relations over an extension are obtained by scalar extension, and the topological image is dense in the geometric profinite image. Its simple Lie ideals over $\K$ come by extension from $\overline\Q$. Thus the geometric action $D$ on the chosen ideal and all its conjugates occur in the rational endomorphism local system after scalar extension. As local systems on the complex curve they are irreducible with dense $\SO_3$ image. Their traces on loops are algebraic integers by the integral lattice in endomorphisms, and they carry polarizable complex variations by Deligne's decomposition \cite[Cor.~4.2.8]{Del}.

Lift the Betti action through $\SL_2\to\SO_3$ after a finite cover. The inverse image of its finitely generated image is a finitely generated linear group. It is residually finite by reduction of a finitely generated coefficient ring at maximal ideals avoiding a specified nonzero entry of $g-1$. Take a finite-index subgroup avoiding $-1$, then pull back its projection. The matrices of the resulting lift $S$ lie in a number field by finiteness of the covering and finite generation. The identity
\[
                     (\operatorname{tr} S(g))^2=1+\operatorname{tr} D(g)
\]
gives integral traces, but it alone does not give real traces.

\lab{Justification of the Hodge input} More explicitly, the Hodge torus acts on the constant algebra of flat endomorphisms, trivially on its center. In the complex matrix block for an irreducible type, this action is by a torus in the projective linear group. Diagonalize it and take a diagonal primitive idempotent. Its type is $(0,0)$ at every point, giving a copy stable under the Hodge decomposition. The flat Hermitian polarization restricts nondegenerately by Hodge definiteness on each type. The same reasoning on ambient tensor constructions gives the fixed part assertion used below. This selects a copy and imposes no Hodge condition on the originally specified projector.

\lab{The trace field} For each embedding, $\bar D\simeq D$ by the invariant Hermitian and symmetric forms. An intertwiner may be scaled to be special orthogonal by irreducibility and odd dimension, in the standard split model. Lift it to obtain $\bar S\simeq S\otimes\epsilon$ for a character with values in $\{\pm1\}$. Restrict to the subgroup generated by squares, of finite index since the group is finitely generated. Its traces now generate a totally real field $k$. Density is unchanged.

The $k$-span $B$ of the matrices of this group is a quaternion algebra. Indeed select four group matrices forming a complex basis of $M_2$ by irreducibility. The trace here is taken in the two-dimensional lift. The trace Gram matrix is invertible over $k$, and tracing products expresses every group matrix in their $k$-span. This proves the dimension and the center and simplicity follow by extension. The integral traces place the group span over $\OO_k$ inside the trace dual of the basis lattice. It is a finite $\OO_k$-module and an order in $B$. Choose a trace-zero $b\in B$ with $b^2$ totally negative by weak approximation, using a square root of $-1$ in each real matrix or Hamilton algebra. Then $L=k(b)$ is a CM splitting field, and we can take $S$ over $L$ with a stable lattice, by applying the order to a full $\OO_L$-lattice. At the distinguished embedding this recovers the initial representation up to conjugation.

\lab{Weight one} For each real place choose one extension to $L$. At a compact place take the entire two-space in bidegree $(1,0)$, polarized by a definite invariant Hermitian form. At a split place write the group in $\SL_2(\R)$. We explain why it has a holomorphic equivariant period line in one half-plane.

On $D$ the invariant symmetric form is homogeneous for the complex variation. In fact the invariant bilinear tensors form a one-dimensional space, stable under the Hodge grading by the fixed part theorem applied to the ambient tensors and Deligne's isotypic decomposition. Equivalently, the variation and its dual on the irreducible factor differ only by a shift. The first Hodge indices are thus symmetric about an integer since there are three dimensions. They cannot all coincide, as the invariant Hermitian form would be definite, whereas by Schur's lemma it is proportional to the indefinite real split form paired with conjugation. There can be no gap in the indices, since transversality would then make the upper filtration a proper flat subbundle. After shifting, the indices are $1,0,-1$. The top line is holomorphic, isotropic for the symmetric form, and nonisotropic for the Hermitian form. In particular it is not real.

Identify $D=\Sym^2 S$. Its isotropic conic is the real Veronese image of $\PP(S)$. The inverse image of the top line gives a holomorphic nonreal line. Its half-plane is constant on the connected universal cover. Take it as $F^1$ for weight one, using the sign of the invariant alternating form on the real plane that polarizes this half-plane. Equivalently the associated invariant Hermitian form is definite with opposite signs on the two Hodge lines. Give the conjugate embedding the conjugate variation, interchanging bidegrees.

For precision about rationality, solve over $k$ for invariant skew-Hermitian forms on $L^2$ relative to $L/k$. These are linear equations on a finite-dimensional $k$-space. At every real place the solution space has dimension one by the forms just constructed and irreducibility. Hence it is a line over $k$. Multiply a generator by a scalar of $k$ with prescribed signs at infinity so that its trace to $\Q$ polarizes the chosen Hodge structures. Indeed each pair of embeddings contributes the real trace of the local skew-Hermitian form, alternating and pairing opposite types, with the positivity sign just chosen. Scale by a positive integer for integrality. This constructs a polarized integral variation of weight one with $L$ acting rationally. By \cite[4.4.3]{Del}, applied to the dual, it is $H^1$ of an abelian scheme over the complex curve, with the field action by rational endomorphisms.

\lab{Arithmetic comparison} The finite covers descend to $\overline\Q$ by Riemann existence and invariance of finite \'etale covers under algebraically closed extension in characteristic zero. Spread the abelian scheme, polarization and generators of the field action after clearing denominators over the fixed covered curve times a smooth connected parameter space over $\overline\Q$. This uses finite presentation, shrinking the parameter space to preserve the abelian scheme and identities. A bad locus with empty generic fiber has constructible nondense image. Transport along a path to an algebraic parameter preserves the Betti representation with its endomorphisms by local constancy over the product. All the resulting data descend to a number field.

Take the corresponding embedding summand $S_\ell$ of $R^1$ by the $L$-action. On the geometric group its adjoint identifies with $D$ by comparison, first on the dense topological group and then by continuity. The geometric intertwiner can be taken over algebraic coefficients by the linear equations on generators, then scaled to respect the forms. In this basis both arithmetic actions take values in $\SO_3$. For each arithmetic element they implement the same conjugation on the geometric image by normality. Its centralizer in $\SO_3$ is trivial by density. Hence the arithmetic actions agree. The assertion on weights follows from the weights $0,1$ of $H^1$, using weight $1$ for $\Q_\ell(-1)$.
\end{proof}

\section{Finiteness up to projective equivalence}
We first record a feature of the tensor category that removes dependence on the degree of a tensor construction. Write $W^{\rm ss}$ for the arithmetic semisimplification and $H=J/R_u(J)$ after connected restriction. Then $H$ acts faithfully on $W^{\rm ss}$, since the kernel on the original group acts trivially on the graded spaces of a composition series and hence is unipotent. The image of $N$ in $H$ is isomorphic to $N$.

\begin{lem}\label{ideals}
Let $H$ be connected reductive over $\K$ with faithful representation $Y$. Every surjection $H\to\PG_2$ gives, under conjugation, one of the three-dimensional simple ideals of $\Lie H$ in $\End Y$. Each such ideal gives at most one conjugacy class of surjection. For a connected normal semisimple subgroup $N$, each such ideal either belongs to $\Lie N$ or centralizes it.
\end{lem}
\begin{proof}
The differential kills the center and is an isomorphism on exactly one simple ideal, as in Theorem~\ref{t:ex}. Equivariance identifies the action on that ideal with the adjoint action of the quotient. All automorphisms of $\mathfrak{sl}_2$ are inner. The last assertion follows because $\Lie N$ is a sum of simple ideals.
\end{proof}

\begin{thm}\label{t:finite}
Fix a degree bound $d$ and the family and $W$ of the preceding section. Let $x$ run over closed points with $[K(x):K]\le d$. Allow an arbitrary finite extension $F/K(x)$ and any irreducible geometric rank-two $V$ over $F$ with
\[
                 \A V\in\langle W_x|_{G_F}\rangle .
\]
Outside a finite set of points depending only on $W,d$, every projectively dense such $V$ has one of the following descriptions after finite extension.
\begin{enumerate}
\item Its projectivization is that of a rank-two summand of first cohomology of an abelian variety. Then $V$ is realized and every $g_\tau\le1$.
\item Its adjoint comes from one of finitely many constant systems in $(\End W^{\rm ss})^N$, after the fixed cover above.
\end{enumerate}
Including the exceptional points, the projectively dense representations with some $g_\tau>1$, and also those failing realization, each occupy only finitely many potential projective classes.
\end{thm}
\begin{proof}
The geometric Lie algebra of the compact image is perfect. Indeed, for connected semisimple geometric closure its $\Q_\ell$-Lie algebra is an ideal by density and normality under conjugation. A complementary factor would have compact image of Lie dimension zero, hence finite image, contradicting density. Here one works on the rational $\Q_\ell$-model before extension of coefficients. Thus the representation on a stable integral lattice is geometrically Lie perfect. By Cadoret--Tamagawa \cite[Thm.~1.1]{CT}, outside finitely many points of bounded degree the section image is open in the arithmetic image. One can apply this on the original curve and then take any lift to the fixed cover. Restriction to a finite extension changes the image by finite index, so the connected closures agree.

After further finite restriction the section is therefore dense in connected $J$. Subquotients of its tensor constructions are algebraic representations of $J$ because the defining subspaces are stable under a dense subgroup. The adjoint is simple and so factors through $H$. The trace form and orientation are preserved by density, and its image is $\SO_3=\PG_2$ by projective density. Apply Lemma~\ref{ideals} with $Y=W^{\rm ss}$. This use of the radical avoids any semisimplicity conjecture for arithmetic cohomology.

If the ideal belongs to $\Lie N$, Theorem~\ref{adj} identifies its arithmetic action with the adjoint of a rank-two abelian summand. At a lift of the point the trace-form argument of Theorem~\ref{t:tr} identifies the two projectivizations. The geometric scalar twist gives realization, and the gap bound follows from the weights of first cohomology. Otherwise the ideal is fixed by connected geometric monodromy. Its action factors through the absolute Galois group of the constant field by the homotopy exact sequence. Concretely its conjugation action through $\operatorname{Aut}(\mathfrak{sl}_2)=\PG_2$ supplies the projective representation without choosing a linear lift. Thus it gives one fixed projective class on all sections, up to finite extension. Conjugacy may be tested on adjoints as before. Different lifts of a point or embeddings of the constant field give at worst finitely many conjugates, since the constant field is finite over $K$.

At each exceptional point repeat Lemma~\ref{ideals} for the reductive quotient of the connected arithmetic closure of that single fiber. It gives only finitely many possible dense projective classes, independently of all finite extensions. Nondense irreducibles are realized by the character argument of Section~2.
\end{proof}

\begin{cor}\label{cy}
Suppose $f$ has geometrically connected fibers of dimension $2r$ with trivial canonical bundle, $r\ge2$, and Kodaira--Spencer map nonzero somewhere. For fixed $d,\ell$, only finitely many closed points of degree at most $d$ can have a projectively dense adjoint $\A V$ as a composition factor of $W_x=H^{2r}(X_{\bar x},\K)(r)$ with some $g_\tau=r$, even after finite extension.
\end{cor}
\begin{proof}
At a nonexceptional point the proof above gives trivial geometric action on the adjoint. As the factor now occurs in $W_x$ itself, exactness of invariants for $N$ puts it in the subquotients of $W^N$. Work on the connected cover and remove the twist. The global invariant cycle theorem \cite[\S4]{Del} identifies this part at a fiber with the image of cohomology of a smooth projective compactification of the total space. The compactification and fiber inclusion can be taken over a number field. The image is a constant subvariation by the fixed part theorem. If it contained a top form it would contain the entire top line throughout the curve since that line has rank one and the Hodge numbers of the fixed part are constant. Its infinitesimal variation would vanish. But the differential on this line is contraction with the Kodaira--Spencer class \cite{Gr}, and contraction with a nowhere vanishing top form identifies the tangent sheaf with the sheaf of $(2r-1)$-forms. Nonvanishing persists on the étale cover and in each conjugate family. Thus the image has neither extreme Hodge type by symmetry. Functorial de Rham comparison on the compactification and fiber and strictness on images \cite{BC} exclude both weights $\pm r$ after twisting, a contradiction.
\end{proof}

The finiteness theorem gives no effective list or control on an individually prescribed exceptional point. The last corollary uses actual occurrence in middle cohomology. In a tensor category the top-line argument would have no such force.

\section{A separate parity test for orthogonal summands}
Here we give a version of the odd-multiplicity argument for a list of orthogonal representations. The extra input in this section is explicit. In particular, no spin-lifting assertion for arbitrary cohomology is used in Theorem~\ref{t:finite} or in the reciprocity argument.

Let $H$ be connected joint monodromy of a finite list of semisimple realized modules over a common finite extension. For a semisimple orthogonal module $D$ of $H$, define $\epsilon_H(D)$ to be the character of
\[
        Z_H=\ker(H^{\rm sc}\longrightarrow H^{\rm der})
\]
obtained by lifting the action of the simply connected derived cover to $\Spn(D)$ and restricting to $Z_H$. Use additive notation for characters into $\mu_2$. In dimensions below three use zero, since the derived action is trivial. The lift exists uniquely by simple connectedness. These characters pull back under enlargement of the list by functoriality of the derived covers. They add on orthogonal sums, by the product of spin groups in the Clifford algebra. Hyperbolic pairs have zero character since the action factors through $Y\oplus Y^\vee$ for a linear group and the derived action on $Y$ has determinant one, so factors through the simply connected $\SL(Y)$. This is the derived-group version of the usual spinoriality test \cite{JS}.

\begin{thm}\label{par}
Suppose $D_1,\ldots,D_s$ are the distinct orthogonal simple types of dimension at least three in finitely many semisimple realized orthogonal systems $Y_j$ after passage to connected joint monodromy. Suppose each $Y_j$ has a lift to $\GS(Y_j)$ with realized full spin module after finite extension. Form the matrix
\[
                 B_{ji}=[Y_j:D_i]\pmod 2 .
\]
If $D_i=\A V$ for a projectively dense geometric rank-two $V$ and the $i$th unit vector lies in the row span of $B$ over $\mathbf F_2$, then $V$ and $\Sym^3 V$ are realized.
\end{thm}
\begin{proof}
Enlarge the list by the spin modules, taking semisimplifications if necessary. In fact the lifts have reductive connected closure since the unipotent radical maps trivially on the vector modules and cannot lie nontrivially in the central torus. The vector and full spin representations together are faithful on the general spin group, as the central kernel on vectors acts by scalars on spinors. Thus on the enlarged group every $Y_j$ has zero character, by restriction of its lift to the derived group. The maps to the old connected group are surjective, preserving simple types and multiplicities. Non-self-dual pairs and symplectic simples with their alternating multiplicity forms are hyperbolic, using a Lagrangian in the latter multiplicity space. The remaining forms split into orthogonal copies. Hence $B(\epsilon_H(D_i))_i=0$ on the enlarged group and the row condition gives $\epsilon_H(\A V)=0$.

The derived lift therefore descends to $H^{\rm der}\to\Spn_3=\SL_2$. The connected center acts trivially on $\A V$ by simplicity and orthogonality. On the finite intersection of the derived group and connected center the lifted matrices are scalars. Extend this character to the connected center, possible by the character theory of diagonalizable groups. The two maps agree on the intersection and give $H\to\GL_2$ with the desired projectivization. Its standard module $U$ is realized since a faithful list tensor-generates the representations of a reductive group \cite[\S2]{DM}. As in Theorem~\ref{t:tr}, $U=V\otimes\lambda$ with $\lambda$ a realized character. This gives both conclusions by finite descent.
\end{proof}

If the $Y_j$ are fixed spaces under subgroups of a finite group acting by isometries, the rows are the parities of fixed dimensions in the multiplicity spaces. Averaging preserves nondegeneracy. For example, the trivial, standard and sign modules of $S_3$ give rows $(1,0,0),(1,1,0),(1,0,1)$ for the whole group, an order-two subgroup and the identity. This isolates the standard column even though its full dimension is even. The spin hypothesis must be supplied for the rows actually used. A vector outside the row span is separated by a formal element of the kernel, which need not arise from any arithmetic sign.
\section{Dependencies and priority}
We use the letters (U), (A), (P), (R$_r$) as mathematical hypotheses. The proposed source is \cite{GLN}. In its challenge file the relevant statements are as follows.
\begin{itemize}
\item The last clause of \texttt{artin\_type\_implies\_artin} is the finite-inertia version. Sen's theorem \cite{Sen} makes inertia finite for de Rham representations with only weight zero. Alternatively one can use the stronger three-way conclusion in the weight-zero-or-one statement and purity for abelian varieties in the all-zero case.
\item The final clause of \texttt{weights\_zero\_one\_iff\_abelian\_varieties} gives a finite image, cyclotomic cancellation to finite image, or a dual of a Tate-module constituent. Positive multiplicity is sufficient. Only the weaker cohomological conclusion is assumed in (A).
\item For \texttt{galois\_to\_automorphic}, the relevant pieces are geometric and pure representations, cuspidality in the Galois-side structure, and place compatibility including purity and Hodge--Tate matching. The statement is parametrized by local correspondence data. The mathematical use assumes the standard local data, normalizations and interpretation of these clauses. A formal comparison against the challenge \cite{MIT} alone does not verify that interpretation. No proof of reciprocity is claimed here.
\end{itemize}

\subsection{Comparison with the proposed input}
For clarity, the chain in \cite{GLN} uses \texttt{GeometricRepresentations} to obtain purity for irreducibles, then \texttt{PureRepresentations} and \texttt{IsGaloisSide} to reach the cuspidality clause. The predicate \texttt{IsPure} at lines 24164--67 tests infinitely many primes and uses the inverse of a power Frobenius. This suffices for the determinant argument. The exponents in \texttt{HasWeights} and \texttt{IsHodgeBasis} (lines 24131--35 and 31961--62) use the inverse cyclotomic character and $z^{-p}\bar z^{-q}$, respectively. At a real place the two embeddings agree. The comparison still requires a classical local correspondence with the specified admissibility data, identification of the formal cuspidal representation and its unramified parameters with the classical ones, and agreement of the de Rham and labelled weight predicates. We assume the classical statements directly. For a separate study of the formal statements see Raum \cite{Raum}.

\subsection{Relation to earlier work}
The rank-two rational corollary is a deduction from the assumed inputs and classical modular realization. It makes no priority claim for modularity. For regular odd modularity see, for example, Zhang \cite{Zhang} and the work cited there. For restrictions on even representations see Calegari \cite{Cal}. No oddness assumption is made in Corollary~\ref{c:Q}. In its regular case the discrete-series parameter forces oddness: after the motivic normalization the associated classical eigenform has nebentype of parity $(-1)^{g+1}$ and the cyclotomic factor in its determinant contributes $(-1)^g$. Tate twists do not change this sign. For repeated weights finite image allows either parity.

Patrikis \cite{Pat,Pat2} studies geometric lifts and compatible systems. The additional question here is occurrence in smooth projective cohomology. For the distinction between projective and linear parameters in mixed parity see also \cite{DL}. Dieulefait \cite{Die} treats modularity of two potentially modular factors of a regular automorphic tensor product. Here the multiplicity space in Theorem~\ref{t:ex} can have any rank. Theorem~\ref{t:tr} combines classical inverse transfer with the mixed-parity motive of Blasius and Rogawski. For other settings compare the finite-field question of Krishnamoorthy and P\'al \cite{KP} and the common isogeny factor problem of Cadoret and Tamagawa \cite{Ghost}. The family argument combines the construction of Corlette and Simpson with bounded-degree specialization and the finite list of simple ideals. These conclusions leave open the general arithmetic endomorphism implication, regular representations without the descent hypothesis in the reciprocity argument, and general patterns mixing zero and large positive gaps. Partial weight one is a genuine issue \cite{MS}.


\begin{thebibliography}{99}
\small\raggedright\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\bibitem{BR} D. Blasius and J. D. Rogawski, \emph{Motives for Hilbert modular forms}, Invent. Math. 114 (1993), 55--87.
\bibitem{BC} O. Brinon and B. Conrad, \emph{CMI Summer School notes on $p$-adic Hodge theory}, 2009.
\bibitem{Ghost} A. Cadoret and A. Tamagawa, \href{https://webusers.imj-prg.fr/~anna.cadoret/Ghosts.pdf}{\emph{Ghosts and families of abelian varieties with a common isogeny factor}}.
\bibitem{CT} A. Cadoret and A. Tamagawa, \href{https://webusers.imj-prg.fr/~anna.cadoret/UOI2.pdf}{\emph{A uniform open image theorem for $\ell$-adic representations II}}, Theorem 1.1.
\bibitem{Cal} F. Calegari, \emph{Even Galois representations and the Fontaine--Mazur conjecture II}, \arx{1012.4819}.
\bibitem{GLN} constantterm, \href{https://github.com/constantterm/gln/blob/2e2c0bfdd88ec0fd0bc137d3b503558aeb2d7474/Challenge.lean}{\texttt{gln}, Challenge.lean}, revision \texttt{2e2c0bfdd88e}, lines 6536--44, 24258--88, 29367--70, 31992--32019, 37661--92.
\bibitem{CS} K. Corlette and C. Simpson, \emph{On the classification of rank-two representations of quasiprojective fundamental groups}, Compos. Math. 144 (2008), 1271--1331, \arx{math/0702287}.
\bibitem{Del} P. Deligne, \emph{Th\'eorie de Hodge II}, Publ. Math. IH\'ES 40 (1971), 5--57, \S4.
\bibitem{DM} P. Deligne and J. S. Milne, \emph{Tannakian categories}, LNM 900 (1982), \S2.
\bibitem{DL} L. Demb\'el\'e, D. Loeffler and A. Pacetti, \emph{Non-paritious Hilbert modular forms}, Math. Z. 292 (2019), 361--385.
\bibitem{Die} L. V. Dieulefait, \emph{Modularity of the factors of an automorphic tensor product}, \href{https://hexagonmath.org/2611.00622}{Hexagon 2611.00622}.
\bibitem{FM} J.-M. Fontaine and B. Mazur, \emph{Geometric Galois representations}, Elliptic Curves, Modular Forms, \& Fermat's Last Theorem, Int. Press, 1995, 41--78.
\bibitem{GJ} S. Gelbart and H. Jacquet, \emph{A relation between automorphic representations of GL(2) and GL(3)}, Ann. Sci. \'Ecole Norm. Sup. 11 (1978), 471--542.
\bibitem{Gr} P. Griffiths, \emph{Periods of integrals on algebraic manifolds II}, Amer. J. Math. 90 (1968), 805--865.
\bibitem{JS} R. Joshi and S. Spallone, \emph{Spinoriality of orthogonal representations of reductive groups}, \arx{1901.06232}.
\bibitem{KP} R. Krishnamoorthy and A. P\'al, \emph{Rank 2 local systems and abelian varieties}, \arx{1809.02106}.
\bibitem{LS} A. Langer and C. Simpson, \emph{Rank 3 rigid representations of projective fundamental groups}, \arx{1604.03252}.
\bibitem{Long} C. D. Long, \emph{Geometric Origin of Tensor Factors on Smooth Quasi-Projective Varieties}, \href{https://hexagonmath.org/2612.12768}{Hexagon 2612.12768}.
\bibitem{MS} R. Moy and J. Specter, \emph{There exist non-CM Hilbert modular forms of partial weight 1}, \arx{1407.3872}.
\bibitem{Pat2} S. Patrikis, \emph{Generalized Kuga--Satake theory and good reduction properties of Galois representations}, \arx{1604.05821}.
\bibitem{Pat} S. Patrikis, \emph{Variations on a theorem of Tate}, \arx{1207.6724}.
\bibitem{Ram} D. Ramakrishnan, \href{https://math.uchicago.edu/~fcale/papers/Ramakrishnan.pdf}{\emph{An exercise concerning the selfdual cusp forms on GL(3)}}, Theorem A.
\bibitem{Raum} M. Raum, \emph{Langlands reciprocity and related conjectures in the Lean repository constantterm/gln}, \href{https://hexagonmath.org/2612.12112}{Hexagon 2612.12112}.
\bibitem{CM} N. Schappacher, \emph{Periods of Hecke characters}, Lecture Notes in Mathematics 1301, Springer, 1988.
\bibitem{Scholl} A. J. Scholl, \emph{Motives for modular forms}, Invent. Math. 100 (1990), 419--430.
\bibitem{Sen} S. Sen, \emph{Continuous cohomology and $p$-adic Galois representations}, Invent. Math. 62 (1980/81), 89--116.
\bibitem{Serre} J.-P. Serre, \emph{Abelian $\ell$-adic representations and elliptic curves}, W. A. Benjamin, 1968.
\bibitem{MIT} A. V. Sutherland, \href{https://math.mit.edu/~drew/gln/}{\emph{Verification files for Lean proofs of Langlands reciprocity for GL$_n$ and related results}}, consulted 30 December 2026.
\bibitem{Zhang} X. Zhang, \emph{On the Fontaine--Mazur conjecture for $p=3$}, \arx{2412.06812}.
\end{thebibliography}
\end{document}